\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\DeclareMathAlphabet{\mathsf}{OT1}{phv}{m}{n}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Arithmetic dependence of multiparticle emission in a conserving Bose model},pdfauthor={Mark Gladden},pdfsubject={C079 / WPG03b coefficient theorem and separate regulated persistence companion}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}\newcommand{\cR}{\mathcal R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diag}{diag}
\title{Arithmetic dependence of multiparticle emission\\in a conserving Bose model}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
The number of particles in the first allowed emission event need not determine its strength. We construct a three-dimensional, total-number-conserving Bose model with positive two-body interactions and any prescribed first connected-tree multiplicity $M\ge3$. Two momentum minima enforce an integer balance; a global sound-energy bound excludes every smaller target count, including finite phonon spectators. With both target bands retained internally, we bound the complete one-pair tree coefficient uniformly on its first energy shell. At depth $\delta=\gamma M^{-4}$, its Bose-normalized integral obeys $\log\cR=-5M\log M+O(M)$ for consecutive-Fibonacci pocket ratios and $\log\cR=-M\log M+O(M)$ when one pocket contains a single outgoing particle. The difference comes from the arithmetic of virtual denominators. These are coefficient-extraction results, not finite-coupling lifetime laws. A separate finite-mode Gaussian-bath Hamiltonian has exact global vacuum survival at least $0.95$ through $\log T=\tfrac34M\log M+O(M)$ under a joint resource scaling; it does not provide microscopic transfer of the coefficient theorem.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
A real linear excitation spectrum does not by itself forbid nonlinear decay of a prepared condensate. Nonlinear resonance and current decay in Bose systems are established phenomena~\cite{arwas,cherny}. Spin--orbit-coupled dressed states also have energy- and momentum-conserving multiband collisional decay~\cite{zhang}. The question here is more specific: can a fixed set of fields with only positive two-body interactions postpone the first tree-emission event to an arbitrary number of outgoing quanta, with the sound branch retained, and how large is its first coefficient?

Consider a reservoir condensate $A$ and two target fields $B_1,B_2$. Two local conversions suffice: $AA\to B_1B_1$ starts an emission event, and $AB_1\to B_1B_1$ adds one target at a time. Both conserve total atom number. We call $B_1$ the \emph{conversion port}, since only this target component occurs at the conversion vertices; the kinetic term mixes both components. The lower target band has minima at longitudinal momenta $1-b$ and $-b$. For a primitive fraction $b=p/M$, their smallest neutral population satisfies
\[
 p(1-b)+(M-p)(-b)=0.
\]
The \emph{first emission count} is the smallest total number of outgoing excitations on a nonzero connected-tree channel. Sound must be included when establishing that count, because it can carry momentum away.

First count and coefficient strength are different questions. In the autonomous, constant-coefficient Hamiltonian below, two families have the same first count, pocket depth, sound speed and field content. Their virtual denominators nevertheless produce different leading logarithmic coefficient laws. The proof combines exclusion of smaller counts with sound present, a complete tree sum through one conversion port with both bands retained, and bounds uniform over the entire first shell.

Several ingredients have close precedents. Son, Stephanov and Yee analyze all-$N$ breakup of a resonance with no bound proper subset and its threshold suppression~\cite{son}. Their result supplies the fixed-count threshold comparison used below. Arithmetic classification of resonances is central to Fermi--Pasta--Ulam--Tsingou theory~\cite{fput}. Its positive-frequency model excludes zero-to-$M$ processes in Theorem~3.8, whereas our target pockets have negative energies relative to the preparation. Tree small-divisor packing belongs to the Siegel--Eliasson tradition; Chierchia and Falcolini's Lemma~5.1 and Appendix~C provide a direct antecedent~\cite{chierchia}. Common-sign trees, factorial amplitudes and their warning of high-multiplicity perturbative breakdown are explicit in Khoze~\cite{khoze}. Here the model-specific conjunction yields two arithmetic classes for the fully Bose-normalized first-shell coefficient.

\paragraph{Observable and order of limits.}
Let $M\ge3$ and $1\le p<M$ be integers with $\gcd(p,M)=1$, and put $b=p/M\in(0,1)$. Let $\B_M$ denote the stripped one-pair tree amplitude, defined precisely in Section~\ref{sec:trees}. The observable proved uniform is
\begin{equation}\label{eq:observable}
\begin{split}
\cR_{M,p}(\delta;b)={ (2\pi)^{1-3(M-1)}\over p!(M-p)!}
\int_{\mathcal C_p}\prod_{i=1}^M d^3k_i\;&\delta^{(3)}\!\left(\sum_i k_i\right)\\[-2pt]
{}\times\delta_{\rm D}\!\left(\sum_i[f_b(k_i)-\delta]\right)&|\B_M(k)|^2.
\end{split}
\end{equation}
Here $\delta_{\rm D}$ is the energy Dirac distribution; the depth is $\delta$. Set $k_0=1/2-b$ and define the fixed labeled nearest-pocket chart
\[
\mathcal C_p=\{(k_1,\ldots,k_M):\ k_{ix}>k_0\ (i\le p),\quad
k_{ix}<k_0\ (i>p)\}.
\]
The first $p$ labels lie in the positive-pocket region and the rest in the negative-pocket region. The shell is separated from the chart boundaries. The population factorials implement identical-boson normalization: summing the $\binom Mp$ label assignments and dividing by $M!$ is equivalent to using this chart and dividing by $p!(M-p)!$. At each fixed $M$ we first extract the coefficient in the pair conversion $\nu$ and the connected-tree expansion. The corresponding formal leading contribution is
\begin{equation}\label{eq:rateinterpretation}
{\Gamma_M^{\text{one-pair, tree}}\over V}
=\rho^{2-M}\nu^2\eta^{2M-4}\cR_{M,p}.
\end{equation}
Only then do we take the uniform large-$M$ asymptotics of $\cR$. No bound here replaces the full finite-coupling dynamics by Eq.~\eqref{eq:rateinterpretation} uniformly in $M$.

\begin{theorem}[Full-shell coefficient classes]\label{thm:main}
Let $M\ge3$ and $1\le p<M$ be integers with $\gcd(p,M)=1$, and put $b=p/M$. Use the Hamiltonian and conventions of Section~\ref{sec:model}. Put
\begin{equation}\label{eq:depth}
C={(2-\sqrt3)^2\over2},\qquad
\gamma={C\over65536},\qquad\delta_M={\gamma\over M^4}.
\end{equation}
The unpaired first shell has exactly $M$ lower-band target excitations and pocket populations $p,M-p$. Every smaller target count is excluded even with arbitrary finite sound spectators. Its complete one-pair coefficient is nonzero. For each fixed $(M,p)$ and each fixed sufficiently small $\eta\ne0$, there is $\nu_0(M,p,\eta)>0$ such that, for $0<|\nu|<\nu_0$, the first-count conclusion persists and the complete connected-tree amplitude is nonzero on a nonempty continued regular shell patch.

Let $F_1=F_2=1$ and $F_{j+1}=F_j+F_{j-1}$. Along $(p,M)=(F_{j-1},F_j)$, $M\to\infty$,
\begin{equation}\label{eq:mainlaws}
\begin{aligned}
\log\cR_{M,p}(\delta_M;p/M)&=-5M\log M+O(M),\\
\log\cR_{M,1}(\delta_M;1/M)&=-M\log M+O(M).
\end{aligned}
\end{equation}
The second law also holds as all integers $M\to\infty$. Constants in the respective $O(M)$ bounds are independent of $M$. Along common Fibonacci denominators,
\begin{equation}\label{eq:ratio}
\log{\cR_{M,1}\over\cR_{M,p}}=4M\log M+O(M).
\end{equation}
The conclusions concern Eq.~\eqref{eq:observable}, not full rates or lifetimes at common finite couplings.
\end{theorem}

\section{Conserving model and modes}\label{sec:model}
Set $\hbar=1$ and $b=p/M\in(0,1)$ for integers $M\ge3$, $1\le p<M$, $\gcd(p,M)=1$. Let $A$ be the reservoir field, $B=(B_1,B_2)^{\mathsf T}$ the target spinor, $n_A=A^\dagger A$, and $n_T=B^\dagger B$. All fields are canonical bosons in three dimensions. With reservoir mass one, density $\rho>0$ and $g=4$, $w=U=1$, define the normal-ordered Hamiltonian
\begin{equation}\label{eq:H}
\begin{split}
H=\int d^3x\,\bigg\{&{\nabla A^\dagger\cdot\nabla A\over2}
+B^\dagger h_b(-i\nabla)B\\
&+{g\over2\rho}:(n_A-\rho)^2:
+{w\over\rho}:(n_A-\rho)n_T:
\\
&+{U\over2\rho}:n_T^2:\\
&+{\nu\over2\rho}(B_1^{\dagger2}A^2+A^{\dagger2}B_1^2)\\
&+{\eta\over2\rho}(B_1^{\dagger2}B_1A+A^\dagger B_1^\dagger B_1^2)
\bigg\}.
\end{split}
\end{equation}
The real conversion parameters are chosen sufficiently small. The kinetic matrix is
\begin{equation}\label{eq:h}
\begin{split}
h_b(k)&=\left[{s^2+|k_\perp|^2\over2}+{7\over8}-\delta\right]I
+s\sigma_z-{\sqrt3\over2}\sigma_x,\\
s&=k_x-k_0,\qquad k_0={1\over2}-b.
\end{split}
\end{equation}
The dispersion is second order in derivatives with a first-order spin--orbit term. The lower and upper eigenvalues are
\begin{equation}\label{eq:bands}
E_\pm(k)={1\over2}\left(\sqrt{s^2+3/4}\pm1\right)^2
+{|k_\perp|^2\over2}-\delta.
\end{equation}
Write $E_-=f_b-\delta$. Its minima are $k_x=1-b,-b$, $k_\perp=0$, both of depth $-\delta$.

Every conversion has two creations and two annihilations. Thus $N=\int(n_A+n_T)$ and continuous canonical momentum are exactly conserved. The Hamiltonian is time independent, and the pair term is not an external parametric drive. It is not Galilean invariant: canonical momentum is not mass current in a synthetic gauge field. Gauging the kinetic shift into $B_j=e^{ik_0x}\widetilde B_j$ inserts spatial phases into the conversion terms, so it does not remove their relative pocket mismatch.

\subsection{Positive interaction and preparation}
In normalized two-particle channels $AA,AB_1,B_1B_1$, the quartic coupling block is
\begin{equation}\label{eq:pairmatrix}
{1\over\rho}\begin{pmatrix}
g&0&\nu\\0&w&\eta/\sqrt2\\\nu&\eta/\sqrt2&U
\end{pmatrix}.
\end{equation}
The remaining $AB_2,B_1B_2,B_2B_2$ channels have positive coefficients $w,U,U$. Schur complementation shows positivity if
\begin{equation}\label{eq:positive}
g,w>0,\qquad U>{\nu^2\over g}+{\eta^2\over2w}.
\end{equation}
At a finite regulator this is operator positivity of the two-body term. The one-body terms are bounded below, so at fixed total number the regulated Hamiltonian is bounded below. Positivity does not imply that the homogeneous preparation is the ground state.

The classical solution is $A=\sqrt\rho$, $B=0$, with the chemical-potential convention already included in Eq.~\eqref{eq:H}. Expanding $A=\sqrt\rho+a$, the reservoir has
\begin{equation}\label{eq:sound}
\Omega(q)=\sqrt{g|q|^2+|q|^4/4}\ge2|q|.
\end{equation}
There is no quadratic reservoir--target mixing. The target pair term is $\nu(B_1^{\dagger2}+B_1^2)/2$, and its density-assisted cubic vertex has strength $\eta/\sqrt\rho$ after the identical-leg derivative. Hence the $M$-leg leading amplitude carries $\rho^{1-M/2}$.

At fixed total atom number the condensate expansion is interpreted with reservoir zero-mode lowering operators, following the established number-conserving Bogoliubov framework~\cite{jiang}. The initial state is the number-conserving Bogoliubov quasivacuum continued from the reservoir preparation. For finite $\nu$, an outgoing quasiparticle is not literally a target-number eigenstate. The leading finite-$N$ zero-mode factor is $\sqrt{(N)_M/N^M}>0$ for $N\ge M$, tending to one at fixed $M$ as $N\to\infty$; it is not the whole finite-size correction, because intermediate energies also change. We do not assert a regulator-independent nonperturbative three-dimensional contact theory. The tree coefficient has no ultraviolet loop integral; loop corrections require a separate physical regularization and renormalization specification.

\subsection{A global band estimate}
With $r=|s|$ and $d=|r-1/2|$,
\begin{equation}\label{eq:globalbound}
\begin{split}
f_b(k)&={d^2\over2}
\left({r+1/2\over\sqrt{r^2+3/4}+1}\right)^2
+{|k_\perp|^2\over2}\\
&\ge C\,\dist(k_x,\{1-b,-b\})^2+{|k_\perp|^2\over2}.
\end{split}
\end{equation}
The ratio increases for $r\ge0$: the numerator of its derivative has sign $3/4+\sqrt{r^2+3/4}-r/2>0$. Its value at zero is $2-\sqrt3$. This proves the bound globally, not merely in an effective-mass approximation. The upper band is everywhere no lower than $E_-$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{pockets.pdf}
\caption{Exact lower-band longitudinal energy above its minimum for $M=13$. Both families have pocket separation one and the same dispersion shape. The Fibonacci choice has $(p,M-p)=(8,5)$; the near-zero choice has $(1,12)$. Integer momentum balance fixes first count $13$ in both, while their internal small denominators differ. Panels (a) and (b) use identical axes; the dotted line marks reservoir momentum zero. The depth is omitted for visibility.}\label{fig:pockets}
\end{figure}

\section{Sound inclusive first count}\label{sec:sound}
\begin{lemma}[Finite sound populations]\label{lem:sound}
Suppose every positive-norm target branch obeys $\omega_j(k)\ge C\dist(k_x,\{a,-b\})^2-\delta_*$, with $a+b=1$, and sound obeys $\Omega(q)\ge c|q|$. If $c\ge2C\max(a,b)$, every momentum-neutral collection of $t\ge1$ targets and any finite number of phonons has energy
\begin{equation}\label{eq:spectator}
E\ge{C\over t}(r-tb)^2-t\delta_*,
\end{equation}
where $r$ is its nearest-positive-pocket population. For $b=p/M$ with $M\ge3$, $1\le p<M$, $\gcd(p,M)=1$, and $1\le t<M$, this is strictly positive if
\begin{equation}\label{eq:firstcondition}
\delta_*<{C\over M^2(M-1)^2}.
\end{equation}
\end{lemma}
\begin{proof}
Write $k_{ix}=k_{ix}^*+\xi_i$ using nearest pocket centers and let $Q$ be total longitudinal phonon momentum. Momentum neutrality gives $\sum_i\xi_i=-Q-(r-tb)$. Cauchy--Schwarz and the triangle inequality imply
\begin{equation}\label{eq:soundmin}
E\ge{C\over t}(Q+W)^2+c|Q|-t\delta_*,\quad W=r-tb.
\end{equation}
The minimum of the first two terms is $CW^2/t$ for $|W|\le ct/(2C)$ and $c|W|-c^2t/(4C)$ otherwise. Since $|W|\le t\max(a,b)$, the hypothesis selects the first case for every pocket assignment. If $t<M$, coprimality gives $|r-tp/M|\ge1/M$. Then $C/(tM^2)-t\delta_*>0$ by Eq.~\eqref{eq:firstcondition}.
\end{proof}
No bound on phonon number appears. A pure collection of nonzero-momentum phonons has positive energy; the collective zero phase/number coordinate is removed by fixing total number and is not counted as an emitted particle. The lemma concerns finite excitation collections in a fixed homogeneous sector. It does not exclude coherent bulk recoil to another global sector, a change of winding, vortices, defects or nucleation.

\subsection{Real modes at weak finite pair conversion}
Let $P=\diag(1,0)$ and $J=\diag(I,-I)$. The target dynamical matrix is
\begin{equation}\label{eq:BdG}
L(k)=\begin{pmatrix}h_b(k)&\nu P\\-\nu P&-h_b(-k)^{\mathsf T}\end{pmatrix}.
\end{equation}
Put $e(k)=E_-(k)$, $s_k=[e(k)+e(-k)]/2$ and $\sigma_k=[e(k)-e(-k)]/2$. At $\nu=0$, Lemma~\ref{lem:sound} for two targets gives
\begin{equation}\label{eq:slb}
s_k\ge s_{\rm lb}:={C\over4M^2}-\delta>0
\end{equation}
for primitive $p/M$, $M\ge3$. The shifted Hermitian form
\begin{equation}\label{eq:K}
J(L-\sigma_k I)=
\begin{pmatrix}h_b(k)-\sigma_kI&\nu P\\
\nu P&h_b(-k)^{\mathsf T}+\sigma_kI\end{pmatrix}
\end{equation}
is at least $(s_k-|\nu|)I$. If $|\nu|<s_{\rm lb}$, similarity to a Hermitian matrix via the positive form proves reality of the shifted spectrum. For a positive-norm eigenvector $x$ with $x^\dagger Jx=1$, its shifted eigenvalue is $x^\dagger J(L-\sigma_k I)x\ge s_k-|\nu|$, since $\norm{x}^2\ge1$. Both particle branches therefore satisfy
\begin{equation}\label{eq:finitepairbound}
\omega_j(k)\ge E_-(k)-|\nu|.
\end{equation}
Apply Lemma~\ref{lem:sound} with $\delta_* =\delta+|\nu|$. At the depth in Eq.~\eqref{eq:depth}, there is a strictly positive weak-$\nu$ interval for each fixed $M$. No fixed interval independent of $M$ follows.

\subsection{Opening and completeness of the first shell}
At $\nu=0$, put $p$ momenta at $1-b$ and $M-p$ at $-b$. Their sum vanishes and their total energy is $-M\delta$. Move one positive-pocket momentum outward by $s>0$ and one negative-pocket momentum by $-s$. Their positive energy costs increase from zero with positive curvature, and reach $M\delta$ at a regular small $s$. The derivative in $s$ there is nonzero. Transverse deformations followed by a radial adjustment give an open energy--momentum shell of dimension $3M-4$. Continuity of the modes and the implicit-function theorem continue that regular shell for sufficiently weak $\nu$ at each fixed $M$.

More is true at the unpaired depth $\delta_M$. On any zero-energy $M$-target shell, choose the nearest centers and write $k_i=k_i^*+\xi_i$. Eq.~\eqref{eq:globalbound} gives
\begin{equation}\label{eq:displacements}
\sum_i|\xi_i|^2\le {M\delta_M\over C},\qquad
\left|\sum_{i\in S}\xi_i\right|\le {1\over256M}
\end{equation}
for every subset $S$. The center sum is the integer $r-p$; Eq.~\eqref{eq:displacements} and momentum neutrality force $r=p$. The upper-band minimum $\tfrac12(1+\sqrt3/2)^2-\delta_M$ exceeds all available negative depth $M\delta_M$, so every outgoing target is in the lower band. At the first total outgoing count there is no room for phonons, because every smaller target count is closed. Thus Eq.~\eqref{eq:observable} covers the whole first shell, not a selected collinear channel.

\subsection{Why the sound hypothesis matters}
A lower channel can reopen if sound is slow. The transparent auxiliary scalar dispersion $\epsilon(k)=[(k_x-3/5)(k_x+2/5)]^2+|k_\perp|^2-1/3200$ has the same $M=5,p=2$ pocket arithmetic and the same conserving conversion structure. With $g=10^{-4}$, reservoir mass $10^4$, $w=U=1$, $\eta=0.01$ and $\nu=10^{-6}$, the sound speed is $10^{-4}$. The positive two-body condition still holds. The momenta
\begin{equation}\label{eq:slowsound}
(k_{1x},k_{2x},q_x)\simeq
(0.61557144,\,0.58442856,\,-1.2)
\end{equation}
form a regular two-target plus one-phonon shell. The retained calculation gives sound energy $1.39942845\times10^{-4}$ and direct cubic matrix element $-2.63360325\times10^{-5}$. This is a numerical counterexample in the stated auxiliary quartic-band model, not a new SOC theorem or a full lifetime calculation. It shows why omitting sound would change the physical first-channel question.

\section{Complete one pair tree coefficient}\label{sec:trees}
At fixed finite $M,p$ and fixed sufficiently small $\eta\ne0$, the connected-tree amplitude has the expansion as $\nu\to0$
\begin{equation}\label{eq:amplitudeexpansion}
\mathcal M_M=\rho^{1-M/2}\nu\eta^{M-2}\B_M+O_\eta(\nu^2).
\end{equation}
The coefficient is evaluated at $\nu=0$. There is no actual spontaneous target production at $\nu=0$: the target vacuum is then invariant. At $\eta=0$, target parity forbids odd multiplicities.

\begin{lemma}[Completeness at the selected order]\label{lem:degree}
The coefficient of one forward pair seed in the connected $M$-target tree amplitude consists exactly of a pair seed followed by $M-2$ forward cubic splittings through the $B_1$ port. Neither target band is removed from internal propagation.
\end{lemma}
\begin{proof}
One pair seed supplies target charge two. Each splitting changes it by at most one, so $M-2$ forward splittings are necessary. A connected tree with $M$ external fluctuation legs obeys $\sum_v(d_v-2)=M-2$: this follows from $\sum_vd_v=2I+M$ and $I=V-1$. The necessary cubic splittings exhaust this excess degree. The seed must therefore use its quadratic condensate piece and every splitting its cubic piece. No quartic contact, reservoir fluctuation vertex, backward splitting or extra degree can occur. The quadratic target matrix is still the full $2\times2$ matrix $h_b$.
\end{proof}
The argument is tree-level. Loops or further seed orders are not bounded by it.

Let $u_i=\langle B_1|u_-(k_i)\rangle>0$ be the external lower-band overlap, choosing eigenvector phases positive at this port. The real negative off-diagonal entry of $h_b$ makes this possible and ensures $u_i\ne0$. For a nonempty proper labeled subset $S$, put
\begin{equation}\label{eq:subset}
P_S=\sum_{i\in S}k_i,\qquad E_S=\sum_{i\in S}E_-(k_i).
\end{equation}
For $2\le|S|\le M-1$, the complement plus a target at $P_S$ has between two and $M-1$ targets, zero total momentum and energy $\lambda_j(h_b(P_S))-E_S$. By Lemma~\ref{lem:sound} this is positive for both internal bands. Consequently
\begin{equation}\label{eq:G}
\begin{split}
G_S&=\langle B_1|(h_b(P_S)-E_SI)^{-1}|B_1\rangle>0,\\
G_S&=\sum_{j=\pm}{|\langle B_1|u_j(P_S)\rangle|^2\over E_j(P_S)-E_S}.
\end{split}
\end{equation}
Define $T_{\{i\}}=u_i$ and
\begin{equation}\label{eq:recursion}
\begin{aligned}
T_S&=-G_S\sum_{\{A,B\}:A\sqcup B=S}T_AT_B,\\
\B_M&=\sum_{\{A,B\}:A\sqcup B=[M]}T_AT_B.
\end{aligned}
\end{equation}
All partitions here are unordered and nonempty. The factors $1/2$ in Eq.~\eqref{eq:H} precisely cancel the two identical-leg derivatives; no extra vertex factorial is inserted in Eq.~\eqref{eq:recursion}.

\begin{proposition}[All-band common sign]\label{prop:sign}
Every seeded two-root binary forest contributing to $\B_M$ has sign $(-1)^{M-2}$. In particular $\B_M$ cannot vanish anywhere on the first shell. The number of labeled forests is $(2M-3)!!$.
\end{proposition}
\begin{proof}
There are $M-2$ internal propagators below the seed. Eq.~\eqref{eq:G} makes each negative physical propagator $-G_S$, and all $M$ external overlaps are positive. This fixes the sign of every term. Joining the two roots at a distinguished seed gives a rooted non-plane full binary tree with $M$ labeled leaves. For $M$ leaves, insertion of an additional labeled leaf has $2M-1$ choices (edges including the stem); starting at one leaf gives $(2M-3)!!$.
\end{proof}
Common-sign factorial tree growth has precedents at multiparticle threshold~\cite{khoze}. Here the diagonal port resolvent gives the sign throughout a finite-depth shell with both internal bands retained; individual off-diagonal inverse entries need not be positive. The proof extends to a Hermitian multiband kinetic matrix with the same lower-channel exclusion, one conversion port and nonzero external overlap. It does not establish a sign theorem for arbitrary multi-port conversion tensors. For finite $\nu$ this is not a sign theorem for the complete tree amplitude. Fix $M,p$ and a sufficiently small $\eta\ne0$ satisfying Eq.~\eqref{eq:positive} at $\nu=0$. Choose a regular unpaired shell point. Its coefficient is nonzero, and the fixed-$\eta$ expansion in Eq.~\eqref{eq:amplitudeexpansion}, together with regular shell continuation, gives $\nu_0(M,p,\eta)>0$ and a nonempty continued shell patch on which the tree amplitude stays nonzero for $0<|\nu|<\nu_0$. Shrink $\nu_0$ to retain positivity and the first-count bound. This is sequential in $\eta$ and $\nu$: the $O_\eta(\nu^2)$ remainder need not be uniform as $\eta\to0$. No punctured two-parameter rectangle or arbitrary simultaneous conversion path is asserted. Full-shell nonvanishing above concerns the unpaired coefficient $\B_M$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{tree_mechanism.pdf}
\caption{A seeded five-leaf tree term. The square is the pair conversion; each filled circle is a cubic conversion that consumes one additional reservoir atom (those reservoir legs are omitted). Open circles are lower-band outgoing targets. A proper subtree has $n$ leaves, $r$ in the positive pocket, central distance $d_S$ and physical propagator $-G_S$ with both bands retained. The arithmetic comparison concerns all tree terms, not this single schematic.}\label{fig:tree}
\end{figure}

\section{Uniform arithmetic bounds on the shell}\label{sec:arithmetic}
Throughout, $1\le p<M$ and $\gcd(p,M)=1$. The packing and resolvent upper bounds in Sections~5.1--5.2 assume consecutive-Fibonacci $b=F_{j-1}/F_j$; Section~5.4 treats $p=1$ separately. For an internal subset $S$ let $n=|S|$ and $r$ count its positive-pocket leaves. Its central momentum is $r-nb$, at distance
\begin{equation}\label{eq:dS}
d_S=\min\{|r-(n-1)b|,\ |r-1-(n-1)b|\}
\end{equation}
from the two minima. Always $2\le n\le M-1$.

\subsection{Fibonacci separation and leaf charging}
\begin{lemma}[Rational separation]\label{lem:dio}
For consecutive-Fibonacci $b=p/M$ and $1\le t<M$,
\begin{equation}\label{eq:dio}
t\norm{tb}_{\mathbb Z}\ge{1\over8}.
\end{equation}
If internal nodes $S\supsetneq T$ have $d_S,d_T<\varepsilon$, then $|S|-|T|>1/(16\varepsilon)$.
\end{lemma}
\begin{proof}
Let $\vartheta=(\sqrt5-1)/2$ and $\varphi=(1+\sqrt5)/2$. For a nearest integer $j$ to $t\vartheta$, its algebraic norm gives
$|t\vartheta-j|\,|t(-\varphi)-j|=|j^2+tj-t^2|\ge1$.
Because $0\le j\le t$, the second factor is at most $\varphi^2t$. Thus $\norm{t\vartheta}_{\mathbb Z}\ge\varphi^{-2}/t$. The convergent error $|b-\vartheta|<M^{-2}$ gives, for $t\le M/2$,
$t\norm{tb}_{\mathbb Z}\ge\varphi^{-2}-t^2/M^2\ge\varphi^{-2}-1/4>1/8$.
For $t>M/2$, coprimality gives $\norm{tb}_{\mathbb Z}\ge1/M>1/(2t)$. Finally, subtracting the nearest-integer relations implicit in Eq.~\eqref{eq:dS} yields $\norm{(|S|-|T|)b}_{\mathbb Z}<2\varepsilon$; apply Eq.~\eqref{eq:dio}.
\end{proof}

\begin{lemma}[Tree small-divisor packing]\label{lem:packing}
Assume the consecutive-Fibonacci hypothesis of Lemma~\ref{lem:dio}. In any seeded two-root forest, the number $N_\varepsilon$ of internal nodes with $d_S<\varepsilon$ satisfies
\begin{equation}\label{eq:packing}
N_\varepsilon\le\min(M,32M\varepsilon),\qquad
\sum_S\log^+(1/d_S)\le M(1+\log32).
\end{equation}
\end{lemma}
\begin{proof}
The leaf sets of tree nodes are nested or disjoint. Keep only marked nodes ($d_S<\varepsilon$), connecting each to its closest marked descendants. A marked terminal has $n-1>1/(8\varepsilon)$ by Eq.~\eqref{eq:dio}, hence contains more than $h=1/(16\varepsilon)$ leaves. A marked node with exactly one closest marked descendant has more than $h$ leaves outside that descendant, by Lemma~\ref{lem:dio}. Charge the entire terminal leaf set in the first case and the leaf-set difference in the second. These charged sets are disjoint: on a comparable chain the differences occupy disjoint annuli, and incomparable nodes have disjoint leaves. If there are $T$ terminals and $U$ unary marked nodes, $(T+U)h\le M$. Marked nodes with two or more children number at most $T$ in any finite forest, by counting edges. Therefore $N_\varepsilon\le2(T+U)\le32M\varepsilon$, and there are only $M-2<M$ internal nodes in total. Integrating the counting function gives
\[
\sum_S\log^+(1/d_S)=\int_0^\infty N_{e^{-u}}\,du
\le M\log32+M.
\]
\end{proof}
This is an application of classical tree-packing strategy~\cite{chierchia}, specialized to leaf counts and two target pockets. It rules out multiplying the worst $M$-dependent gap at every internal node.

\subsection{Resolvents throughout the finite-depth shell}
Continue to assume $b=F_{j-1}/F_j$. By Eq.~\eqref{eq:displacements}, an internal momentum differs from its center by at most $1/(256M)$. Since $d_S\ge1/[8(n-1)]\ge1/[8(M-2)]$, this is at most $d_S/32$. Also
$E_S+\delta\le(M+1)\delta_M$.
For $M\ge3$,
\begin{equation}\label{eq:gapfull}
\begin{split}
\lambda_{\min}(h_b(P_S)-E_SI)
&\ge C(31/32)^2d_S^2-(M+1)\delta_M\\
&\ge {C\over2}d_S^2.
\end{split}
\end{equation}
For the last inequality it suffices to use
$(M+1)\delta_M/(Cd_S^2)\le (M+1)(M-2)^2/(1024M^4)<1/1024$.
This establishes a uniform full-shell estimate, not a threshold-center extrapolation. Hence
\begin{equation}\label{eq:Gupper}
G_S\le {2\over C}\max(1,d_S^{-2}).
\end{equation}
External overlaps are at most one. Since $(2M-3)!!\le2^MM!$, Lemma~\ref{lem:packing} gives
\begin{equation}\label{eq:ampupper}
|\B_M(k)|\le M! A_0^M,\qquad A_0={4096e^2\over C}.
\end{equation}

\subsection{A lower factorial family}
Choose the balanced word whose number of positive symbols among the first $n$ leaves is $r_n=\lfloor nb\rfloor$. Its total at $n=M$ is $p$ and its partial central sums lie in $[-1,0]$. Form a comb with successive initial subsets of this word; the pair seed joins the $(M-1)$-leaf comb to the final leaf. On the full shell, Eq.~\eqref{eq:displacements} keeps all its internal momenta in a fixed compact interval. Here $|k_0|\le1/2$, so $|P_{Sx}-k_0|\le3/2+1/768$, transverse norms are at most $1/768$, and $-E_S\le M\delta_M$. The largest eigenvalue of the shifted matrix $h_b(P_S)-E_SI$, obtained from Eq.~\eqref{eq:bands}, is consequently less than $8$. Thus $G_S\ge1/8$.

External momenta lie within $1/(256M^{3/2})<1/16$ of a pocket. From the lower-band projector,
\begin{equation}\label{eq:overlap}
u_i^2={1\over2}\left(1-{s_i\over\sqrt{s_i^2+3/4}}\right),
\end{equation}
so $u_i\ge1/4$ on either pocket chart. Permuting the distinct labels within each pocket gives at least $p!(M-p)!/2$ distinct comb forests; only the two bottom leaves can be interchanged without changing the comb. Since $\binom Mp\le2^M$, common signs yield
\begin{equation}\label{eq:amplower}
|\B_M(k)|\ge {p!(M-p)!\over2}
(1/4)^M(1/8)^{M-2}\ge M!64^{-M}.
\end{equation}
Together Eqs.~\eqref{eq:ampupper}--\eqref{eq:amplower} prove
\begin{equation}\label{eq:fibamp}
\log|\B_M(k)|=\log M!+O(M)
\end{equation}
uniformly on the entire Fibonacci shell. This bound does not claim convergence of $|\B_M|/M!$ to a fixed exponential base.

\subsection{The single positive particle family}
Set $p=1$, $b=1/M$, with unchanged depth, sound and dispersion shape. Every internal $d_S$ is at least $1/M$, so Eq.~\eqref{eq:displacements} and the same subtraction estimate imply
$G_S\le2M^2/C$.
Counting trees therefore gives
\begin{equation}\label{eq:p1upper}
|\B_M|\le M!M^{2M}K_+^M
\end{equation}
for an absolute constant $K_+>0$.

For the lower bound let the seed join the single positive leaf to a balanced binary tree on $L=M-1$ negative leaves. A pure-negative subtree of $n\ge2$ leaves has center $-n/M$. Relative to the negative minimum its displacement is $-(n-1)/M$. The map $r\mapsto\sqrt{r^2+3/4}$ is $1$-Lipschitz, so its longitudinal positive energy is at most one half the squared distance to that minimum. Shell displacement at most $1/(256M)$ and $-E_S\le n\delta_M$ give
\begin{equation}\label{eq:p1denom}
0<E_-(P_S)-E_S\le2{(n-1)^2\over M^2}.
\end{equation}
At these compact momenta the lower-band port weight is at least $1/16$. Retaining its term in Eq.~\eqref{eq:G} gives
\begin{equation}\label{eq:p1G}
G_S\ge {M^2\over32(n-1)^2}.
\end{equation}

To quantify balance, split each subtree into floor and ceiling halves. At depth $\ell$ there are at most $2^\ell$ nodes with at most $\lceil L/2^\ell\rceil$ leaves. For $h=\lceil\log_2L\rceil$,
\begin{equation}\label{eq:balancedsize}
\begin{split}
\sum_{S\text{ internal}}\log(n_S-1)
&\le\sum_{\ell=0}^{h-1}2^\ell\log(L/2^\ell)\\
&\le(4\log2)L.
\end{split}
\end{equation}
Here $n_S-1\le L/2^\ell$ at depth $\ell$. The last bound follows by setting $j=h-\ell$ and using $\sum_{j\ge1}j/2^j=2$ and $2^h<2L$. There are $M-2$ internal nodes. Distinct labelings number at least $(M-1)!/2^{M-2}$, since at most one factor two per internal node is lost to a child interchange. Combining Eq.~\eqref{eq:p1G}, Eq.~\eqref{eq:balancedsize}, the external lower bound and common signs gives
\begin{equation}\label{eq:p1lower}
|\B_M|\ge (M-1)!\,M^{2(M-2)}K_-^M
\end{equation}
for a fixed $K_->0$. Stirling's formula and Eqs.~\eqref{eq:p1upper}--\eqref{eq:p1lower} prove, uniformly on this shell,
\begin{equation}\label{eq:p1amp}
\log|\B_M(k)|=3M\log M+O(M).
\end{equation}
Here a pocket approaches the reservoir momentum as $M$ grows. Many internal denominators can be small simultaneously, unlike the Fibonacci family. The extra $2M\log M$ is not just a change in the number of diagrams.

\section{Full shell measure and coefficient laws}\label{sec:measure}
We now give the measure bound without replacing the energy delta distribution by a broadened peak. Fix the balanced population chart and its center tuple $k^*$. Use orthogonal center-of-mass coordinates $z_0=M^{-1/2}\sum_i\xi_i$ and relative coordinates $z\in\R^D$, $D=3(M-1)$. The transformation has determinant one and
\begin{equation}\label{eq:jacobian}
\delta^{(3)}\!\left(\sum_i k_i\right)=M^{-3/2}\delta^{(3)}(z_0).
\end{equation}
On $z_0=0$, let $F(z)=\sum_i f_b(k_i^*+\xi_i(z))$ and $E=M\delta_M$.

\begin{lemma}[Uniform radial shell measure]\label{lem:measure}
There are fixed positive $a_-,a_+$ independent of $M,p$ such that the shell measure without $|\B_M|^2$ satisfies
\begin{equation}\label{eq:measurebound}
\begin{split}
a_-^M\Xi_M\ \le&\int_{\mathcal C_p}\prod_i d^3k_i\,
\delta^{(3)}\!\left(\sum_i k_i\right)
\delta_{\rm D}\!\left(\sum_i f_b(k_i)-E\right)\\
\le&\ a_+^M\Xi_M,\qquad
\Xi_M={M^{-3/2}\pi^{D/2}E^{D/2-1}\over\Gamma(D/2)}.
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
In $|\xi_x|\le1/16$ around either minimum the longitudinal second derivative is
\[
1-{3/4\over(s^2+3/4)^{3/2}},\qquad |s|\in[7/16,9/16].
\]
It lies between $1/8$ and $1$; the transverse second derivatives equal one. Orthogonal restriction to the relative subspace preserves these bounds. Set $\mu=1/8$, $\Lambda=1$. Since $F(0)=0$ and $\nabla F(0)=0$, along every unit relative direction $\theta$ and within that chart,
\[
{\mu r^2\over2}\le F(r\theta)\le{\Lambda r^2\over2},\qquad
\mu r\le\partial_rF(r\theta)\le\Lambda r.
\]
The radius $\sqrt{2E/\mu}$ is below $1/16$ for all $M\ge3$, so each ray crosses $F=E$ exactly once, at a radius $r_\theta$ between $\sqrt{2E/\Lambda}$ and $\sqrt{2E/\mu}$. Eq.~\eqref{eq:displacements} excludes any additional shell points outside these pocket neighborhoods. Radial elimination gives
\[
\int_{\R^D}\delta_{\rm D}(F-E)\,dz
=\int_{\mathbb S^{D-1}}{r_\theta^{D-1}\over\partial_rF(r_\theta\theta)}\,d\theta.
\]
Its integrand lies between $(2E/\Lambda)^{(D-2)/2}/\Lambda$ and $(2E/\mu)^{(D-2)/2}/\mu$. Multiply by $|\mathbb S^{D-1}|=2\pi^{D/2}/\Gamma(D/2)$ and by Eq.~\eqref{eq:jacobian}. All remaining constants are between fixed constants to power $M$, proving Eq.~\eqref{eq:measurebound}.
\end{proof}
The estimates are valid for every direction in the relative subspace. They retain the radial derivative, the center-of-mass Jacobian and the gamma-function normalization.

\begin{proof}[Proof of the coefficient laws in Theorem~\ref{thm:main}]
For either population family,
\begin{equation}\label{eq:boseentropy}
\log[p!(M-p)!]=M\log M+O(M).
\end{equation}
For the Fibonacci family this follows by writing the population entropy, which lies between $0$ and $M\log2$; for $p=1$ it is simply $\log((M-1)!)$. From Lemma~\ref{lem:measure}, $D=3M-3$ and $E=\gamma M^{-3}$,
\begin{equation}\label{eq:measurelog}
\begin{split}
\log\Xi_M
&=(D/2-1)\log E-\log\Gamma(D/2)\,+O(M)\\
&=-6M\log M+O(M).
\end{split}
\end{equation}
The $(2\pi)$ normalization in Eq.~\eqref{eq:observable} contributes only $O(M)$. Squaring the full-shell amplitude bounds supplies $2M\log M+O(M)$ for Fibonacci and $6M\log M+O(M)$ for $p=1$. Subtract Eq.~\eqref{eq:boseentropy} and add Eq.~\eqref{eq:measurelog}; the coefficients are $2-1-6=-5$ and $6-1-6=-1$. The ratio follows by subtraction. The first-count and noncancellation statements were proved in Sections~\ref{sec:sound} and~\ref{sec:trees}.
\end{proof}

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{log_budget.pdf}
\caption{Exact leading $M\log M$ bookkeeping, not a numerical extrapolation. The full shell measure contributes $-6$ and Bose population division contributes $-1$. Squared amplitudes contribute $+2$ for Fibonacci offsets or $+6$ for a single positive-pocket particle, giving $-5$ and $-1$.}\label{fig:budget}
\end{figure}

\paragraph{Limits of fixed-count threshold laws.}
At fixed $M$, the familiar threshold shell exponent is $(3M-5)/2$~\cite{son}. That alone does not yield Eq.~\eqref{eq:mainlaws}: its coefficient can itself grow factorially with $M$. Here the two-sided amplitude estimates are uniform on the moving finite-depth shell. Dropping Bose division, replacing total energy $M\delta$ by $\delta$, or omitting $\Gamma(D/2)$ would each change the answer. The theorem fixes $\delta_M=\gamma M^{-4}$ and does not assert these coefficients for an arbitrary depth path.

\section{Fixed count threshold checks}\label{sec:checks}
An exactly evaluated SOC threshold coefficient at $M=5,p=2$ is
\begin{equation}\label{eq:exactfive}
|\B_5^0|^2={37655712739441412353515625\over611784327168}.
\end{equation}
The lower-band port overlaps at the positive and negative minima are $1/2$ and $\sqrt3/2$, respectively; both are included. The anisotropic quadratic form is $\xi_x^2/8+|\xi_\perp|^2/2$. Its determinant contributes $32^{(M-1)/2}$, yielding
\begin{equation}\label{eq:fivephase}
\cR_{5,2}(\delta)\sim {25\sqrt5\over576\pi^5}|\B_5^0|^2\delta^5
=1.9520264104\ldots\times10^{10}\delta^5.
\end{equation}
Two supplied scrambled-Sobol integrations with 65,536 directions at $\delta=10^{-6}$ give $1.9537147851\times10^{-20}$ and $1.9537156036\times10^{-20}$. At $10^{-8}$ the ratio to Eq.~\eqref{eq:fivephase} is $1.000008665$ in the retained run. Figure~\ref{fig:threshold} shows these fixed-$M$ threshold checks. The theorem depth for $M=5$ is $\delta_5=\gamma/5^4\simeq8.76425412\times10^{-10}$, below both sampled depths. These numerical checks test the approach to the fixed-count quadratic-shell formula; they do not test the moving-depth large-$M$ law. Two scrambles do not give interval-certified errors or a full finite-conversion rate.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{threshold_check.pdf}
\caption{Replayed source data for the $M=5,p=2$ SOC shell integral. (a) Sample-count convergence at $\delta=10^{-6}$, with the orange cross marking a second independent Sobol scramble at 65,536 directions. (b) The two depth values $10^{-6}$ and $10^{-8}$ check consistency with the analytic quadratic-shell limit; the connecting line is a guide, not a fitted convergence order. Both vertical axes show $10^6$ times the relative excess over Eq.~\eqref{eq:fivephase}, on a linear scale in (a) and a logarithmic scale in (b). Neither sampled depth equals the theorem depth $\delta_5$.}\label{fig:threshold}
\end{figure}

\paragraph{Reproducibility and verification scope.}
Code and exact arithmetic certificates accompany the article. A scoped Lean development checks the five-particle rational recurrence and selected algebraic bounds. The physical all-band identification, shell asymptotics and operator persistence theorem have analytical proofs here but are not formalized. The evidence supplement records the exact coverage and reproducibility details.

\begin{table*}[t]
\caption{Two different Hamiltonians and observables. The appendix is not a later approximation order of the coefficient problem.}\label{tab:models}
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.22\textwidth}p{0.25\textwidth}p{0.23\textwidth}p{0.25\textwidth}@{}}
\toprule
Hamiltonian & Observable & Limits & Established conclusion\\
\midrule
Three-field conserving SOC model, Eq.~\eqref{eq:H}
& Bose-normalized integral of the complete one-pair connected-tree coefficient
& Extract at fixed $M$ first; then $M\to\infty$ at $\delta=\gamma M^{-4}$
& $\log\cR=-5M\log M+O(M)$ or $-M\log M+O(M)$, according to pocket arithmetic\\[5pt]
Finite-mode Gaussian bath with an exact reservoir atom ledger, Appendix~\ref{app:persistence}
& Global bare-vacuum survival $S_m(t)$ under exact unitary dynamics
& Joint scaling of volume, density and coupling; unrestricted bath occupations
& $S_m(t)\ge0.95$ for $|t|\le T_m$ and $\log T_m=\tfrac34m\log m+O(m)$; no eventual-decay conclusion\\
\bottomrule
\end{tabular}
\end{table*}

\section{Physical scope and related persistence results}\label{sec:scope}
The main theorem does not control higher pair-seed orders, loop corrections, higher outgoing multiplicities, finite-density composite channels or collective motion outside the fixed sector. These are separate questions even when a fixed-$M$ tree expansion is accurate. A fixed-$M$ remainder in Eq.~\eqref{eq:amplitudeexpansion} has no implied common-$M$ constant. The coefficient ratio in Eq.~\eqref{eq:ratio} is therefore not an ordering of exact lifetimes.

Free-particle exclusion alone does not bound an interacting low-count sector: correlations and virtual sound can change its energy. Controlling that sector requires inequalities for the specified interacting Hamiltonian and the actual conversion source. Auxiliary binding and spectral models in the companion evidence illustrate this distinction; their changed masses, densities, counterterms and sources do not establish preemption in Eq.~\eqref{eq:H}.

Appendix~\ref{app:persistence} gives a genuine exact-unitary lower bound in a different, fully specified finite-mode Gaussian-bath model. Its survival observable is the global bare-vacuum return probability. Finitely many bath modes still have unlimited occupations. Its volume, density and effective mixing scale together with $M$; it neither takes the thermodynamic limit first nor proves eventual decay. Generic long-lived states, quasimodes and prethermal control have substantial prior literature~\cite{yin,abanin,gallone}, as do Fock-space Agmon and locator arguments~\cite{landscape}. The applicable locality, domain and commutator hypotheses must be checked for this observable and scaling. In particular, Gallone's discussion allows extensions to infinite-dimensional on-site spaces under additional assumptions~\cite[remark (vi) after Theorem~1.1]{gallone}; oscillator occupation alone is not an obstruction.

There are also rigorous dynamical Fr\"ohlich reductions. Lampart and Triay's effective-model paper explicitly includes dynamics~\cite{lampart}; Corollary~1.6(c) of the mathematical companion proves norm convergence of unitary evolutions for convergent initial data in its single-impurity Gross--Pitaevskii limit~\cite{lampartmath}. The missing bridge here is not an absence of dynamical effective theory. It is a source- and sector-resolved approximation valid on the growing target-count, volume and time scales of this different conversion problem.

\paragraph{Deferred extensions.}
The lineage contains a fixed-irrational-pocket sequence and formal dimension-dependent coefficient formulas. We do not use them in Theorem~\ref{thm:main}; the fixed-irrational version requires additional constrained-minimum and shell-localization estimates. The physical condensate completion presented here is three dimensional. No true infinite one-dimensional condensate or optical-apparatus realization is asserted. The fixed-irrational extension is source-backed but is not a consequence of substituting an irrational number into the rational theorem.

\section{Conclusion}
Positive two-body interactions, total-number conservation and a real linear spectrum are compatible with an arbitrarily prescribed first connected-tree emission count in this three-field model. Sound matters: its global momentum cost is part of the exclusion theorem. The complete one-pair coefficient remains nonzero when both target bands propagate internally. Its arithmetic dependence survives integration over the entire first shell, producing the distinct $-5$ and $-1$ coefficients of $M\log M$. Turning those coefficient laws into microscopic lifetime statements requires additional uniform dynamical control, which neither the present tree argument nor the separate regulated persistence theorem supplies.

\appendix
\section{Exact persistence in a separate regulated model}
\label{app:persistence}
\label{app:regulated-persistence}

This appendix concerns a different Hamiltonian from the coefficient problem
in the main text. It proves a lower bound on the \emph{global bare-vacuum
survival probability} for a finite-mode Gaussian sound field coupled to
number-conserving target conversion through one reservoir mode. Phonon
occupations are unrestricted. The result is exact for the Hamiltonian
specified here; no approximation of a microscopic propagator is asserted.
Its joint volume, density, and coupling scaling is part of the theorem.

\subsection{The regulated Hamiltonian and its domain}

Fix integers $m\geq16$ and $1\leq a<m$ with $\gcd(a,m)=1$, and set
\begin{equation}
 \begin{aligned}
 \kappa&=\frac{(2-\sqrt3)^2}{2},&
 \vartheta&=\frac{\kappa}{65536},\\
 \bar\kappa&=\kappa-\vartheta,&
 \beta&=\frac{a}{m},\\
 \epsilon_m&=\vartheta m^{-4}.
 \end{aligned}
 \label{eq:reg-constants}
\end{equation}
The torus has side $\ell_m=2\pi m^3$ and volume $v_m=\ell_m^3$.
The target momenta form
$\mathcal K_m=m^{-3}\mathbb Z^3\cap[-2,2]^3$, with
$k_m=\#\mathcal K_m=(4m^3+1)^3$ spatial modes per internal state.
Both internal states $s=1,2$ are retained. Their one-body matrix is
\begin{equation}
 \begin{aligned}
 k_*&=\frac12-\beta,\qquad \xi_k=k_x-k_*,\\
 \mathfrak h_{\beta,m}(k)&=
 \left[\frac{\xi_k^2+|k_\perp|^2}{2}
       +\frac78-\epsilon_m\right]I\\
 &\quad+\xi_k\sigma_z-\frac{\sqrt3}{2}\sigma_x.
 \end{aligned}
 \label{eq:reg-onebody}
\end{equation}
The sound momenta are
$\mathcal Q_m=(m^{-3}\mathbb Z^3\cap[-4,4]^3)\setminus\{0\}$.
With sound annihilators $\alpha_q$, define
\begin{equation}
 \begin{aligned}
 \mathcal B_m&=\sum_{q\in\mathcal Q_m}\omega_q\alpha_q^\dagger\alpha_q,\\
 \omega_q&=\sqrt{4|q|^2+|q|^4/4}\geq2|q|,\\
 \mathcal P_{\rm ph}&=\sum_q q\alpha_q^\dagger\alpha_q .
 \end{aligned}
 \label{eq:reg-bath}
\end{equation}
There is no zero oscillator. This removes the global phase coordinate at
fixed atom number, but imposes no phonon-number cutoff.

Let $\mathsf N_m=\lceil m^{12}v_m\rceil$ and
$\varrho_m=\mathsf N_m/v_m\geq m^{12}$. Write $d_{s,k}$ for target
annihilators, $z$ for the zero-momentum reservoir annihilator, and
$\mathsf n=\sum_{s,k}d_{s,k}^\dagger d_{s,k}$. The atomic Hilbert space is
the finite-dimensional subspace with
$\mathsf n+z^\dagger z=\mathsf N_m$; equivalently, its $n$th summand has
$n$ targets and reservoir state $|\mathsf N_m-n\rangle$, for
$0\leq n\leq\mathsf N_m$. Tensor it with the full bosonic Fock space over
$\mathbb C^{\#\mathcal Q_m}$. All operators below are restricted to the
zero eigenspace of the total momentum
$\sum_{s,k}k d_{s,k}^\dagger d_{s,k}+\mathcal P_{\rm ph}$.
Phonons are atom-number-neutral degrees of freedom of this specified model.

Define the cutoff fields, density, and projected density shifts by
\begin{equation}
 \begin{aligned}
 \Psi_s(x)&=v_m^{-1/2}\sum_{k\in\mathcal K_m}d_{s,k}e^{ik\cdot x},
 \\
 \mathcal T(x)&=\sum_{s=1}^2\Psi_s^\dagger(x)\Psi_s(x),\\
 \mathcal R_q&=\sum_{s,k:\,k,k+q\in\mathcal K_m}
                    d_{s,k}^\dagger d_{s,k+q},\\
 f_q&=\chi_q\sqrt{\frac{|q|^2}{2\omega_q}}.
 \end{aligned}
 \label{eq:reg-fields}
\end{equation}
where $\chi_q$ is real and even and $|\chi_q|\leq1$.
The choice $\chi_q=1$ throughout the cutoff is allowed.
The Hamiltonian is exactly $\mathcal H_m=\mathcal D_m+\mathcal W_m$, where
\begin{align}
 \mathcal D_m={}&d\Gamma(\mathfrak h_{\beta,m})+\mathcal B_m
       +\mathcal V_{\rm dens}\nonumber\\
       &+\mathcal V_{\rm rep}
       +\frac{\mathsf n^2}{\varrho_m v_m},\label{eq:reg-diagonal}\\
 \mathcal V_{\rm dens}={}&\frac1{\sqrt{\varrho_m v_m}}
       \sum_q f_q\nonumber\\
       &\quad\times(\mathcal R_{-q}\alpha_q+
                         \mathcal R_q\alpha_q^\dagger),\nonumber\\
 \mathcal V_{\rm rep}={}&\frac1{2\varrho_m}
                      \int :\mathcal T(x)^2:\,dx,\nonumber\\
 \mathcal W_m={}&\mathcal W_{1,m}^++\mathcal W_{2,m}^+
                      \nonumber\\
                      &+(\mathcal W_{1,m}^+)^\dagger
                      +(\mathcal W_{2,m}^+)^\dagger,\nonumber\\
 \mathcal W_{1,m}^+={}&\frac{\lambda}{2\sqrt{\varrho_m}}
                        \frac{z}{\sqrt{\mathsf N_m}}
          \int\Psi_1^{\dagger2}(x)\Psi_1(x)\,dx,\nonumber\\
 \mathcal W_{2,m}^+={}&\frac{\mu_m}{2}
                        \frac{z^2}{\mathsf N_m}
          \int\Psi_1^{\dagger2}(x)\,dx,\nonumber\\
 \lambda={}&10^{-3},\qquad \mu_m=10^{-6}m^{-10}.
 \label{eq:reg-conversion}
\end{align}
All integrals are over the torus. The repulsion and the displayed uniform
depletion term are positive; no one-body polaron subtraction is made.
The reservoir factors have norm at most one on the relevant atomic
sectors. Every monomial conserves total atom number and canonical momentum.
In particular, $\mathcal R_q$ lowers target momentum by $q$, fixing the
signs in $\mathcal V_{\rm dens}$. Conversion changes target count only by
one or two, and the only conversion out of the bare vacuum creates two
targets. Denote that normalized bare state by $|\varnothing_m\rangle$.

\begin{lemma}[Domain and compact resolvent]
\label{lem:reg-domain}
For each fixed $m$, $\mathcal D_m$ and $\mathcal H_m$ are self-adjoint and
bounded below on $\operatorname{Dom}(\mathcal B_m)$, with common form
domain $\operatorname{Dom}(\mathcal B_m^{1/2})$. They have compact
resolvent, also after restriction to total momentum zero. These assertions
do not require truncating oscillator occupations.
\end{lemma}
\begin{proof}
All atomic operators in \eqref{eq:reg-diagonal}--\eqref{eq:reg-conversion}
are bounded because the atomic space is finite dimensional. Moreover,
\[
 \begin{aligned}
 \|\alpha_q u\|\leq\omega_q^{-1/2}\|\mathcal B_m^{1/2}u\|,
 \\
 \|\alpha_q^\dagger u\|
 \leq\omega_q^{-1/2}\|\mathcal B_m^{1/2}u\|+\|u\|.
 \end{aligned}
\]
The finite sum defining $\mathcal V_{\rm dens}$ is therefore infinitesimally
operator-bounded, and infinitesimally form-bounded, relative to
$\mathcal B_m$. The self-adjointness and lower-bound conclusions follow
from bounded perturbation and relative-bound-zero perturbation theory.
The bath has finitely many frequencies, each strictly positive. Thus only
finitely many occupation vectors have energy below any fixed threshold,
and its resolvent is compact. Equivalence of the perturbed and unperturbed
graph norms preserves this compactness. The conserved momentum defines a
reducing subspace, so restriction preserves all these properties.
\end{proof}

\subsection{An interacting barrier below the selected target count}

The elementary bound $\mathcal R_q^\dagger=\mathcal R_{-q}$ and
$\|\mathcal R_q\|_{n}\leq n$ follows by expressing $\mathcal R_q$ on the
$n$-target sector as the sum of $n$ one-particle partial shifts, each of
norm at most one. It includes both internal states.

\begin{proposition}[Whole-sector lower bound]
\label{prop:reg-sector}
Let $\mathcal D_{m,n}$ be the restriction of $\mathcal D_m$ to target
count $n$ and total momentum zero. Set
\begin{equation}
 \begin{aligned}
 d_m&=\frac1{v_m}\sum_{q\in\mathcal Q_m}
              \frac{|\chi_q|^2}{8+|q|^2/2}<1,\\
 g_m&=\frac{\bar\kappa}{2m^3}.
 \end{aligned}
 \label{eq:reg-gap}
\end{equation}
For $1\leq n<m$,
\begin{equation}
 \begin{aligned}
 \mathcal D_{m,n}&\geq
 \frac{\kappa}{nm^2}-n\epsilon_m-
                   \frac{2d_m n^2}{\varrho_m}\\
                   &\geq g_m.
 \end{aligned}
 \label{eq:reg-sectorbound}
\end{equation}
On $n=0$, the only zero-energy vector is $|\varnothing_m\rangle$;
the remaining spectrum is at least $2m^{-3}>g_m$.
\end{proposition}
\begin{proof}
The lower eigenvalue of \eqref{eq:reg-onebody}, with
$r=|k_x-k_*|$, is
\[
 \frac12(r-\tfrac12)^2
 \left(\frac{r+\tfrac12}{\sqrt{r^2+3/4}+1}\right)^2
       +\frac{|k_\perp|^2}{2}-\epsilon_m.
\]
The ratio is increasing for $r\geq0$ and has minimum $2-\sqrt3$.
Write $\mathfrak d_\beta(x)=\operatorname{dist}(x,\{1-\beta,-\beta\})$.
Consequently, for both internal bands,
\begin{equation}
 \mathfrak h_{\beta,m}(k)\geq
 \left[\kappa\mathfrak d_\beta(k_x)^2
               +\frac{|k_\perp|^2}{2}-\epsilon_m\right]I.
 \label{eq:reg-pocketbound}
\end{equation}
For each $q$, complete a square with half the oscillator energy. Define
\[
 \mathcal C_q=\alpha_q+
       \frac{2f_q\mathcal R_q}{\omega_q\sqrt{\varrho_m v_m}}.
\]
As a quadratic-form identity,
\begin{align*}
 \mathcal B_m+\mathcal V_{\rm dens}
 ={}&\frac12\mathcal B_m+
 \sum_q\frac{\omega_q}{2}\mathcal C_q^\dagger\mathcal C_q\\
 &-\frac2{\varrho_m v_m}
                     \sum_q\frac{|f_q|^2}{\omega_q}\mathcal R_{-q}\mathcal R_q\\
 \geq{}&\frac12\mathcal B_m-\frac{2d_m n^2}{\varrho_m}.
\end{align*}
Only commutation of target and bath operators is used; the different
$\mathcal R_q$ need not commute. Here
$|f_q|^2/\omega_q=|\chi_q|^2/(8+|q|^2/2)$, and
\[
 d_m\leq\frac{(8+m^{-3})^3}{8(2\pi)^3}<1.
\]
Dropping the positive atomic interactions leaves the operator lower
bound $d\Gamma(\mathfrak h_{\beta,m})+\mathcal B_m/2
-2d_mn^2/\varrho_m$.

For any momentum basis configuration, assign each target its nearest
longitudinal pocket, and let $r_+$ be the number assigned to $1-\beta$.
If $Q$ is the total longitudinal bath momentum, momentum conservation and
Cauchy--Schwarz give the lower bound
\[
 \frac{\kappa}{n}(Q+r_+-n\beta)^2+|Q|
                   -n\epsilon_m-\frac{2d_mn^2}{\varrho_m}.
\]
Put $u=r_+-n\beta$. Since $|u|\leq n$ and $2\kappa<1$,
$\kappa(Q+u)^2/n+|Q|\geq\kappa u^2/n$ for all real $Q$.
Coprimality implies $|u|\geq1/m$ when $1\leq n<m$.
This proves the first inequality in \eqref{eq:reg-sectorbound} as an
operator inequality, not only on factorized states. The first two terms
are at least $\bar\kappa m^{-3}$, while the density correction is at most
$2d_mm^2/\varrho_m$. The sufficient condition
$\varrho_m\geq4d_mm^5/\bar\kappa$ is satisfied by
$\varrho_m\geq m^{12}$ for $m\geq16$ and proves the second inequality.
The $n=0$ assertion follows directly from \eqref{eq:reg-bath}.
\end{proof}

Thus arbitrary virtual sound dressing and target correlations cannot
produce a negative-energy state with $1\leq n<m$ in this scaling.
The proposition does not exclude positive-energy binding below a free
breakup threshold.

\subsection{Conversion norms and the outer boundary}

Let $\Pi_m=\mathbf1_{\{\mathsf n<m\}}$ in the momentum-zero space. The
norms below act on whole target sectors tensored with the full bath space.
\begin{lemma}[Bosonic block estimates]
\label{lem:reg-blocknorms}
For target count $n$,
\begin{align}
 \left\|\int\Psi_1^{\dagger2}\Psi_1\,dx\right\|_{n\to n+1}
     &\leq n\sqrt{n+1}\sqrt{k_m/v_m},\nonumber\\
 \left\|\frac{\mu_m}{2}\int\Psi_1^{\dagger2}\,dx\right\|_{n\to n+2}
     &\leq|\mu_m|(n+2)\sqrt{k_m}.
 \label{eq:reg-bosonnorms}
\end{align}
In particular, with
\begin{equation}
 \begin{aligned}
 j_{1,m}&=\frac{|\lambda|}{2\sqrt{\varrho_m}}
                (m+2)^{3/2}\sqrt{k_m/v_m},\\
 j_{2,m}&=|\mu_m|(m+2)\sqrt{k_m},\\
 J_m&=\frac1{64}m^{-9/2},
 \end{aligned}
 \label{eq:reg-J}
\end{equation}
all blocks with endpoints at most $m+1$ are controlled, and
\begin{equation}
 \begin{aligned}
 \|\Pi_m\mathcal W_m\Pi_m\|
      &\leq4(j_{1,m}+j_{2,m})\leq J_m,\\
 \|(1-\Pi_m)\mathcal W_m\Pi_m\|&\leq J_m,\\
 q_m:=\frac{J_m}{g_m}&=\frac{m^{-3/2}}{32\bar\kappa}<\frac1{32}.
 \end{aligned}
 \label{eq:reg-smallnorm}
\end{equation}
The exact bare-vacuum source norm is
\begin{equation}
 \begin{aligned}
 \sigma_m&:=\|\mathcal W_m|\varnothing_m\rangle\|\\
   &=|\mu_m|\sqrt{k_m/2}\sqrt{1-1/\mathsf N_m}\\
   &=O(m^{-11/2}).
 \end{aligned}
 \label{eq:reg-source}
\end{equation}
\end{lemma}
\begin{proof}
Pair the cubic integral between unit vectors in the $n$ and $n+1$
sectors and use Cauchy--Schwarz in $x$. The two squared integrals are
bounded by $n$ and $n(n+1)k_m/v_m$, respectively: the latter follows
from the evaluation norm
$\|\Psi_1(x)\|_{n\to n-1}\leq\sqrt{nk_m/v_m}$.
For the pair integral, the kernel $k\mapsto-k$ has Hilbert--Schmidt
norm $\sqrt{k_m}$. Its creation norm is at most
$\sqrt{(n+1)(n+2)k_m}$, which gives the deliberately loose second bound.
On vacuum its norm is exactly $\sqrt{2k_m}$ before multiplication by
$\mu_m/2$ and the reservoir factor. Spectator internal states cause no
change to these bounds, and the reservoir factors only decrease them.

Apply the scalar block-matrix row and column bounds to the number bands.
Internal rows have at most two blocks of each step size. An outward
block can end at either $m$ or $m+1$, so it is essential to include the
latter boundary sector; no larger count is reached from $\Pi_m$ in one
step. These estimates imply the factor $4$ in \eqref{eq:reg-smallnorm}.
For completeness, $m+2\leq9m/8$ and $\sqrt{k_m}\leq9m^{9/2}$ give
\[
 \begin{aligned}
 4(j_{1,m}+j_{2,m})\leq{}&4m^{-9/2}
   \biggl[\frac{9\cdot10^{-3}(9/8)^{3/2}}{2(2\pi)^{3/2}}\\
       &\qquad+\frac{81\cdot10^{-6}}8\biggr]\\
 <{}&\frac1{64}m^{-9/2}.
 \end{aligned}
\]
Finally $q_m$ is decreasing in $m$ and its value at $m=16$ is less than
$1/32$. Only the pair term acts nontrivially on vacuum, proving
\eqref{eq:reg-source}.
\end{proof}

\subsection{A number-sector quasimode estimate}

The following elementary lemma records the operator interface used here.
Its resolvent expansion and quasimode estimate use established localization
and long-time stability methods~\cite{landscape,yin,abanin}. The count-two
source and bounded count steps give the particular boundary exponent.
No lower spectral bound is placed on the high-count region.
\begin{lemma}[Barrier penetration]
\label{lem:reg-abstractbarrier}
Let $D=\bigoplus_{n=0}^{N}D_n$ be self-adjoint, $W$ bounded and
self-adjoint, and $H=D+W$. Let $g>0$ and $0\le J<g$. For an integer $4\leq m\leq N$, put
$P=\mathbf1_{\{n<m\}}$. Suppose a normalized $v\in\mathcal H_0$
satisfies $Dv=0$, $D\geq g$ on $P\mathcal H\ominus\mathbb Cv$,
$Wv\in\mathcal H_2$, and $W$ changes $n$ by at most two. Assume
\[
 \begin{aligned}
 \|PWP\|&\leq J,\qquad\|(1-P)WP\|\leq J,\\
 q&=J/g\leq1/32.
 \end{aligned}
\]
The outward norm includes the sectors $n=m,m+1$ when present. With
$\sigma=\|Wv\|$ and $b_m=\lceil(m-2)/2\rceil$, there is a normalized
eigenvector $\psi$ of $PHP$ with eigenvalue $e\leq0$, such that its
extension by zero satisfies
\begin{align}
 \|\psi-v\|&\leq\frac{\sqrt2\,\sigma}{g-J},\nonumber\\
 |e|&\leq\frac{\sigma^2}{g-J},\label{eq:reg-dressing}\\
 \|(H-e)\psi\|&\leq\frac{Jq^{b_m}}{1-q},
 \nonumber\\
 \|e^{-itH}v-e^{-ite}v\|
    &\leq\frac{2\sqrt2\,\sigma}{g-J}
                         +\frac{|t|Jq^{b_m}}{1-q}.
 \label{eq:reg-duhamel}
\end{align}
\end{lemma}
\begin{proof}
Write $Q=P-|v\rangle\langle v|$, $s=Wv$, and
$A=QDQ+QWQ\geq g-J$. The scalar Schur complement
$-x-\langle s,(A-x)^{-1}s\rangle$, for $x<g-J$, has exactly one
zero $e\leq0$. Indeed it is strictly decreasing, tends to $+\infty$
as $x\to-\infty$, is nonpositive at zero, and is negative for
$0<x<g-J$. The Schur-complement formula proves that $e$ is the only
spectrum below $g-J$ and is a simple eigenvalue. Choose
$\psi=\alpha v+\xi$ with $\alpha>0$, $\xi\in Q\mathcal H$. Then
$\xi=-\alpha(A-e)^{-1}s$, so
$\|\xi\|\leq\sigma/(g-J)$ and
$\|\psi-v\|^2=2(1-\alpha)\leq2\|\xi\|^2$.
The same Schur complement gives the bound on $|e|$.

Put $R_e=(QDQ-e)^{-1}$. The resolvent expansion
\[
 (A-e)^{-1}=R_e\sum_{r=0}^{\infty}(-QWQR_e)^r
\]
converges in norm because $\|R_e\|\leq1/g$.
Diagonal resolvents preserve target count. Starting from $s$ in count
two, reaching count at least $m-2$ requires at least
$r_0=\lceil(m-4)/2\rceil$ factors of $QWQ$. Hence
\[
 \|\mathbf1_{\{n\geq m-2\}}\psi\|
       \leq\frac{\sigma}{g}\frac{q^{r_0}}{1-q}.
\]
Only this tail couples out of $P$, and $\sigma\leq J$. Therefore the
full residual is at most
$J(\sigma/g)q^{r_0}/(1-q)\leq Jq^{b_m}/(1-q)$.
The extended vector belongs to $\operatorname{Dom}(H)$ because $P$
reduces $D$ and $W$ is bounded. The exact Duhamel identity gives
$\|e^{-itH}\psi-e^{-ite}\psi\|\leq|t|\|(H-e)\psi\|$.
Using the dressing estimate at both endpoints proves
\eqref{eq:reg-duhamel}.
\end{proof}

\subsection{Global survival and its scope}

\begin{theorem}[Exact regulated-model persistence]
\label{thm:reg-persistence}
For the Hamiltonian \eqref{eq:reg-diagonal}--\eqref{eq:reg-conversion},
define the global survival observable and the explicit lower-bound time
\begin{equation}
 \begin{aligned}
 S_m(t)&=|\langle\varnothing_m|e^{-it\mathcal H_m}
                         |\varnothing_m\rangle|^2,\\
 T_m&=\frac{1-q_m}{8J_mq_m^{\lceil(m-2)/2\rceil}}.
 \end{aligned}
 \label{eq:reg-survivaltime}
\end{equation}
Uniformly in the primitive pocket fraction $a/m$ and the allowed $\chi$,
\begin{equation}
 \begin{aligned}
 S_m(t)&\geq0.95\quad(|t|\leq T_m),\\
 \log T_m&=\frac34m\log m+O(m).
 \end{aligned}
 \label{eq:reg-mainresult}
\end{equation}
For every fixed $0<\zeta<3/4$, one also has
\begin{equation}
 \sup_{|t|\leq\exp[(3/4-\zeta)m\log m]}(1-S_m(t))\longrightarrow0.
 \label{eq:reg-asymptoticsurvival}
\end{equation}
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:reg-abstractbarrier} using
Proposition~\ref{prop:reg-sector} and Lemma~\ref{lem:reg-blocknorms}.
For $|t|\leq T_m$, the norm error in \eqref{eq:reg-duhamel} is at most
$2\sqrt2/31+1/8$. Projection onto the orthogonal complement of the
initial bare state gives
\[
 1-S_m(t)\leq(2\sqrt2/31+1/8)^2<0.05.
\]
Since $q_m=(32\bar\kappa)^{-1}m^{-3/2}$ and
$\lceil(m-2)/2\rceil=m/2+O(1)$, taking logarithms in
\eqref{eq:reg-survivaltime} yields \eqref{eq:reg-mainresult}.
For the shorter interval in \eqref{eq:reg-asymptoticsurvival}, the
Duhamel term tends to zero as
$\exp[-\zeta m\log m+O(m)]$, and the dressing term tends to zero
because $\sigma_m/g_m=O(m^{-5/2})$.
\end{proof}

This is not ground-state stability. Put $a$ targets at momentum
$(1-\beta,0,0)$ and $m-a$ at $(-\beta,0,0)$, each in its lower-band
spinor, with bath vacuum and reservoir population $\mathsf N_m-m$.
Both pockets belong to the grid and the resulting Fock state $\Phi_m$
has total momentum zero. Its density-linear and conversion expectations
vanish. Put $n_+=a$, $n_-=m-a$. If $u_+,u_-$ are the normalized
spinors, the repulsion expectation is
\[
 \begin{aligned}
 &\frac1{2\varrho_m v_m}\biggl[\sum_{s=\pm}n_s(n_s-1)\\
 &\qquad+2n_+n_-(1+|\langle u_+,u_-\rangle|^2)\biggr]\\
 &\hspace{20pt}\leq\frac{m^2}{\varrho_m v_m}.
 \end{aligned}
\]
Consequently,
\[
 \begin{aligned}
 \langle\Phi_m,\mathcal H_m\Phi_m\rangle
       &\leq-m\epsilon_m+\frac{2m^2}{\varrho_m v_m}\\
       &<-\frac{\vartheta}{2m^3}.
 \end{aligned}
\]
Meanwhile \eqref{eq:reg-source} and \eqref{eq:reg-dressing} give
$|e|\leq[2592\cdot10^{-12}/(31\bar\kappa)]m^{-8}
<\vartheta/(4m^3)$ for $m\geq16$. Thus the full Hamiltonian has
spectrum strictly below the protected quasimode energy.

\begin{remark}[Resources and nontransfer boundary]
The scaling is
$\ell_m\asymp m^3$, $v_m\asymp m^9$,
$\varrho_m\asymp m^{12}$, $\mathsf N_m\asymp m^{21}$,
$\mu_m=10^{-6}m^{-10}$, with fixed $\lambda=10^{-3}$ and fixed momentum
cutoffs. Effective cubic mixing decreases through the factor
$\varrho_m^{-1/2}$, although $\lambda$ is fixed. The box gap is used
explicitly; taking infinite volume first removes a hypothesis of the
proof. The high-count region contains all populations through
$\mathsf N_m$, not a single prescribed composite, and every phonon
occupation is included. Its spectrum need not be computed.

The conclusion supplies no eventual decay, linewidth, mean lifetime,
or equality for a lifetime. Recurrence and a nondecaying component remain
possible. The coefficient $3/4$ comes from the selected resource powers,
not the arithmetic coefficient classes in the main text. This appendix
does not promote those selected connected-tree coefficients to exact
finite-coupling decay predictions. The reservoir ledger is exact here,
but neither reservoir nonlinearities nor conversion through nonzero
reservoir modes have been derived or bounded as microscopic errors.
\end{remark}

The proof uses standard square completion, spectral perturbation,
Neumann-series localization, and quasimode estimates. Rigorous
metastability, prethermal control, and Fock-space localization are
substantial methodological antecedents~\cite{yin,abanin,gallone,landscape},
not consequences of this appendix. Their hypotheses are not invoked as
proofs for the unbounded-occupation model here.
For a microscopic extension, a sufficient route is to prove the same
low-count lower bounds, source property, and boundary-block norms
directly for that microscopic Hamiltonian after subtracting its actual
reservoir ground energy. The required zero-target gap must also be
established. The barrier lemma would then apply directly, without an
exponentially long effective-propagator approximation. Those microscopic
inequalities are not proved here. Existing dynamical validity results
for other impurity problems do not supply them~\cite{lampart,lampartmath}.
In particular, \cite[Corollary~1.6(c)]{lampartmath} gives norm convergence
of dynamics in its single-impurity Gross--Pitaevskii setting. The missing
interface here is sector- and source-resolved control for the different
growing-target conversion problem, not the absence of any dynamical
Fr\"ohlich validity theorem.

{\small\setlength{\bibsep}{3pt}
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{14}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Arwas and Cohen(2017)]{arwas}
Geva Arwas and Doron Cohen.
\newblock Superfluidity in {Bose--Hubbard} circuits.
\newblock \emph{Physical Review B}, 95:\penalty0 054505, 2017.
\newblock \doi{10.1103/PhysRevB.95.054505}.
\newblock URL \url{https://arxiv.org/abs/1612.00251v2}.

\bibitem[Cherny et~al.(2009)Cherny, Caux, and Brand]{cherny}
Alexander~Yu. Cherny, Jean-S{\'e}bastien Caux, and Joachim Brand.
\newblock Decay of superfluid currents in the interacting one-dimensional
  {Bose} gas.
\newblock \emph{Physical Review A}, 80:\penalty0 043604, 2009.
\newblock \doi{10.1103/PhysRevA.80.043604}.
\newblock URL \url{https://arxiv.org/abs/0906.2314v2}.

\bibitem[Zhang et~al.(2013)Zhang, Zhang, Ji, Du, Zhai, Deng, Chen, Zhang, and
  Pan]{zhang}
Long Zhang, Jin-Yi Zhang, Si-Cong Ji, Zhi-Dong Du, Hui Zhai, Youjin Deng, Shuai
  Chen, Peng Zhang, and Jian-Wei Pan.
\newblock Stability of excited dressed states with spin-orbit coupling.
\newblock \emph{Physical Review A}, 87:\penalty0 011601(R), 2013.
\newblock \doi{10.1103/PhysRevA.87.011601}.
\newblock URL \url{https://arxiv.org/abs/1208.4941v2}.

\bibitem[Son et~al.(2022)Son, Stephanov, and Yee]{son}
Dam~Thanh Son, Mikhail Stephanov, and Ho-Ung Yee.
\newblock Fate of multiparticle resonances: From {Q}-balls to {$^3$He}
  droplets.
\newblock \emph{Physical Review A}, 106:\penalty0 L050801, 2022.
\newblock \doi{10.1103/PhysRevA.106.L050801}.
\newblock URL \url{https://arxiv.org/abs/2112.03318v1}.

\bibitem[Bustamante et~al.(2019)Bustamante, Hutchinson, Lvov, and
  Onorato]{fput}
Miguel~D. Bustamante, Kevin Hutchinson, Yuri~V. Lvov, and Miguel Onorato.
\newblock Exact discrete resonances in the {Fermi--Pasta--Ulam--Tsingou}
  system.
\newblock \emph{Communications in Nonlinear Science and Numerical Simulation},
  73:\penalty0 437--471, 2019.
\newblock \doi{10.1016/j.cnsns.2019.03.004}.
\newblock URL \url{https://arxiv.org/abs/1810.06902v1}.

\bibitem[Chierchia and Falcolini(1994)]{chierchia}
Luigi Chierchia and Corrado Falcolini.
\newblock A direct proof of a theorem by {Kolmogorov} in {Hamiltonian} systems.
\newblock \emph{Annali della Scuola Normale Superiore di Pisa, Classe di
  Scienze (4)}, 21\penalty0 (4):\penalty0 541--593, 1994.
\newblock URL \url{https://www.numdam.org/item/ASNSP_1994_4_21_4_541_0/}.

\bibitem[Khoze(2014)]{khoze}
Valentin~V. Khoze.
\newblock Multiparticle {Higgs} and vector boson amplitudes at threshold.
\newblock \emph{Journal of High Energy Physics}, 2014\penalty0 (7):\penalty0
  008, 2014.
\newblock \doi{10.1007/JHEP07(2014)008}.
\newblock URL \url{https://arxiv.org/abs/1404.4876v3}.

\bibitem[Jiang and Caves(2016)]{jiang}
Zhang Jiang and Carlton~M. Caves.
\newblock Particle-number-conserving {Bogoliubov} approximation for
  {Bose--Einstein} condensates using extended catalytic states.
\newblock \emph{Physical Review A}, 93:\penalty0 033623, 2016.
\newblock \doi{10.1103/PhysRevA.93.033623}.
\newblock URL \url{https://arxiv.org/abs/1503.02132v2}.

\bibitem[Yin et~al.(2025)Yin, Surace, and Lucas]{yin}
Chao Yin, Federica~M. Surace, and Andrew Lucas.
\newblock Theory of metastable states in many-body quantum systems.
\newblock \emph{Physical Review X}, 15:\penalty0 011064, 2025.
\newblock \doi{10.1103/PhysRevX.15.011064}.
\newblock URL \url{https://arxiv.org/abs/2408.05261v2}.

\bibitem[Abanin et~al.(2017)Abanin, Roeck, Ho, and Huveneers]{abanin}
Dmitry Abanin, Wojciech~De Roeck, Wen~Wei Ho, and Fran{\c c}ois Huveneers.
\newblock A rigorous theory of many-body prethermalization for periodically
  driven and closed quantum systems.
\newblock \emph{Communications in Mathematical Physics}, 354:\penalty0
  809--827, 2017.
\newblock \doi{10.1007/s00220-017-2930-x}.
\newblock URL \url{https://arxiv.org/abs/1509.05386v3}.

\bibitem[Gallone(2026)]{gallone}
Matteo Gallone.
\newblock On exponentially long prethermalization timescales in isolated
  quantum systems.
\newblock \emph{Studies in Applied Mathematics}, 157\penalty0 (3):\penalty0
  e70311, 2026.
\newblock \doi{10.1111/sapm.70311}.
\newblock URL \url{https://arxiv.org/abs/2604.13781v2}.

\bibitem[Balasubramanian et~al.(2020)Balasubramanian, Liao, and
  Galitski]{landscape}
Shankar Balasubramanian, Yunxiang Liao, and Victor Galitski.
\newblock Many-body localization landscape.
\newblock \emph{Physical Review B}, 101:\penalty0 014201, 2020.
\newblock \doi{10.1103/PhysRevB.101.014201}.
\newblock URL \url{https://arxiv.org/abs/1908.05283v2}.

\bibitem[Lampart and Triay(2025{\natexlab{a}})]{lampart}
Jonas Lampart and Arnaud Triay.
\newblock Validity of the {Fr\"ohlich} model for a mobile impurity in a
  {Bose--Einstein} condensate.
\newblock \emph{Physical Review A}, 112:\penalty0 053319, 2025{\natexlab{a}}.
\newblock \doi{10.1103/3zd3-rxhp}.
\newblock URL \url{https://arxiv.org/abs/2411.11655v3}.

\bibitem[Lampart and Triay(2025{\natexlab{b}})]{lampartmath}
Jonas Lampart and Arnaud Triay.
\newblock The excitation spectrum of a {Bose} gas with an impurity in the
  {Gross--Pitaevskii} regime.
\newblock \emph{Archive for Rational Mechanics and Analysis}, 249:\penalty0 44,
  2025{\natexlab{b}}.
\newblock \doi{10.1007/s00205-025-02112-0}.
\newblock URL \url{https://arxiv.org/abs/2401.14911v2}.

\end{thebibliography}
}
\end{document}